\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Pointwise Equidistribution in Moving Diagonal Rectangles for Positive-Entropy Toral Measures},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}

\newcommand{\law}{\operatorname{Law}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\sm}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}

\title[Pointwise Equidistribution in Moving Rectangles]{Pointwise Equidistribution in Moving Diagonal Rectangles for Positive-Entropy Toral Measures}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
For any hyperbolic toral automorphism $\gamma\in\SL_2(\Z)$ and any ergodic $\gamma$-invariant probability $\lambda$ on $\R^2/\Z^2$ of positive entropy, we prove that for $\lambda$-almost every $v$ and every $C>0$, the moving-rectangle averages $(RH)^{-1}\int_b^{b+H}\int_0^R \delta_{D_s T_t L(v)}\,ds\,dt$ converge to Haar probability on $\SL_3(\R)/\SL_3(\Z)$ as $R,H\to\infty$ independently, uniformly for $|b|\le C(R+H)$ (and along any fixed positive mesh with arbitrary grid phases). Along single moving rays $|t|\le CR$, all weak limits are probabilities whose $D$-ergodic components have positive entropy and whose $T$-averages converge uniformly to Haar. The proof combines uniform martingale and maximal tightness estimates building on the companion no-escape paper~\cite{PerEsc} with a conditional resampling identity and Einsiedler--Katok--Lindenstrauss measure rigidity, without invoking Shi's classification.
\end{abstract}

\maketitle

\section{Statement}
On $X=\SL_3(\R)/\SL_3(\Z)$ let $m$ be Haar probability and put
\[
 D_s=\diag(e^{-s/2},e^{-s/2},e^s),\quad
 T_t=\diag(e^{-t},e^t,1),\quad U(u)=I+uE_{31}.
\]
Suppose a probability $\lambda$ on the row torus $\R^2/\Z^2$ is
invariant and ergodic with positive entropy under $v\mapsto v\gamma$
for a hyperbolic $\gamma\in\SL_2(\Z)$. Choose $h>0$, $g\in\SL_2(\R)$
with $\diag(e^{-h},e^h)g=g\gamma^{-2}$, and write
\[
 L(v)=\diag(g,1)\sm{I_2}{0}{-v}{1}\Z^3.
\]
\begin{theorem}\label{main}
For $\lambda$-almost every $v$, for every finite $C>0$, as
$R,H\to\infty$ independently, uniformly for $|b|\le C(R+H)$,
\[
 \frac1{RH}\int_b^{b+H}\!\int_0^R
       \delta_{D_s T_t L(v)}\,ds\,dt \longrightarrow m .
\]
The same conclusion holds for normalized sums over any fixed
positive mesh in either or both variables, with arbitrary grid phases.
\end{theorem}
The second interval can grow arbitrarily slowly and can move by a
distance comparable with the longer side. In particular its location
and length may be chosen after seeing the point. The eigenbasis
$g$ matters in the transverse direction.

\section{What this gives in a single direction}
Write $P_R(z)=R^{-1}\int_0^R\delta_{D_s z}\,ds$. Limits are taken
in the one-point compactification $\bar X$, with infinity fixed.
\begin{theorem}\label{rays}
On the same full-measure set, for $R\to\infty$, $|t|\le CR$,
all limits of $P_R(T_t L(v))$ are probabilities on $X$. Almost every
ergodic component of each such limit for the $D$ flow has positive
entropy at time one. Moreover, writing $\mathcal M_C(v)$ for this
set of limits, we have
\[
 \frac1H\int_0^H (T_u)_*\nu\,du\longrightarrow m
 \qquad(H\to\infty),\quad\text{uniformly in }\nu\in\mathcal M_C(v).
\]
\end{theorem}
In particular the entropy assertion holds at $t=0$ and after
removing the fixed factor $\diag(g,1)$ there. We do not conclude
that every element of $\mathcal M_C(v)$ equals $m$.

\paragraph{Strategy.}
Use the conditional estimates in \cite[Sections~1--2, 9--11]{PerEsc} with
a concentration bound uniform over linearly many translates.
Along a suitable grid, a change in the still unobserved part of
the source is transmitted to the observed lattice by the identical
unipotent shear. Two conditionally independent samples therefore
give an exponentially backward-asymptotic pair of distinct lattices.
Zero entropy would force them to coincide. On rectangles, higher
rank measure rigidity then identifies Haar measure.

\paragraph{Standing setup.}
As in \cite[Section~6]{PerEsc}, pass to each of the at most two ergodic
components for $\gamma^2$, which have positive entropy. Let $\mu$
be the suspension law on lattices obtained by averaging $T_u L(v)$
over $0\le u<h$ and that component. It has compact support $K_0$
and is ergodic for the flow $T$. Choose a small $\tau>0$ with
$F=T_\tau$ ergodic, use $\Delta=2\tau/3$ and put $B=D_\Delta$.

\section{The filtration and averaging sets}
Take the finite positive-entropy partition of \cite[Sections~1 and~6]{PerEsc}.
For $\xi$ the sigma field of its past through time zero, two typical
points in a common past satisfy $x'=U(y(x')-y(x))x$, with a bounded
measurable coordinate $y$. Indeed their projections agree by
periodicity, and the small relative shear is unique. In each small
partition cell use a local flow box for $U$ and its time coordinate.
The mesh can be made small enough that the whole short displacement
stays inside the box. Write $\xi_i=F^{-i}\xi$. These fields increase
to the full field since the diameters of their atoms are
$O(e^{-\tau i})$ for $i\ge0$. Use the reversed construction separately
for $F^{-1}$, exchanging the first two axes as in~\cite{PerEsc}.

We average over $1\le k\le K$ and an integer interval $I$ of length
$J\ge1$ with $|j|\le C(K+J)$ throughout, always with $K\to\infty$.
Denote this operation by $\mathrm{Av}_{K,I}$. For any fixed bounded
measurable $f$, almost surely
\begin{equation}\label{source}
 \mathrm{Av}_{K,I} f(F^{k+j}L)\longrightarrow\mu(f)
\end{equation}
uniformly in these intervals. Indeed the multiplicities of $k+j$
are trapezoidal with maximum $\min(K,J)$, supported in an interval
of size $O_C(K+J)$ about zero. Center $f$ and use two-sided
Birkhoff and summation by parts. The largest absolute centered
partial sum in that range is $o(K+J)$, and
$(K+J)\min(K,J)\le2KJ$. The same applies with either sign of $j$,
and in reversed time.

All almost-sure arguments will be used for only countably many
tests and integer $C$. Weak limits of pairs on $K_0\times\bar X$
can be tested against a fixed bounded measurable function of the
source times a continuous target function, provided we impose
\eqref{source} also for its errors of continuous $L^1(\mu)$
approximation. We impose these requirements below before choosing
the point or the windows.

\section{Uniform bounds for the random errors}
Here is the estimate needed for tightness. For each of the three
tests in \cite[Sections~9--10]{PerEsc} write $V_{k,n}$ for the bounded
majorant there, after shifting it to the initial point. In either
time orientation,
\[
 0\le V_{k,n}\le1,\quad V_{k,n}\in\xi_{k-b_n+l_n},\qquad
 \EE(V_{k,n}\mid\xi_{k-b_n})\le a_n\le A e^{-\alpha n},
\]
where $a_n$ are deterministic, $\alpha>0$, $l_n=O(n+1)$ and
$b_n$ depends only on $n$. We use membership notation for
measurability. Set $V_{k,n}=0$ for $n>k\Delta$ as in~\cite{PerEsc}.
For every sufficiently large integer $M$ we claim
\begin{equation}\label{tail}
 \limsup_{K\to\infty}\ \sup_I
 \mathrm{Av}_{K,I}\sum_{n\ge M} V_{k,n}(F^jL)
 \ \le C_1\sum_{n\ge M}a_n
\end{equation}
almost surely, with $C_1$ depending only on $C$.

First let $J\le K$, so $|j|\le 2CK$. Center each variable by
subtracting the displayed conditional expectation, giving $Y_{k,n}$.
For fixed $n,j$, split $k$ into residues modulo $l_n+1$. In each
class $Y_{k,n}(F^jL)$ are bounded martingale differences, by nesting.
For $n\le L_K=\lceil B_0\log(2K)\rceil$, Azuma's inequality and
a union over the residues give, for fixed $\epsilon>0$,
\[
 \PP\left(\left|\sum_{k\le K}Y_{k,n}(F^jL)\right|
 >\frac{\epsilon K}{L_K}\right)
 \le 2(l_n+1)\exp\left(-\frac{c\epsilon^2 K}{L_K^3}\right)
\]
for large $K$, using at most $2K/(l_n+1)$ terms per class.
This is summable even after summing over all relevant $n,j$.
The expected sum of the uncentered tails $n>L_K$ over all $k,j$
is $O_C(K^2 e^{-\alpha L_K})$, summable for $B_0>4/\alpha$.
Borel--Cantelli proves \eqref{tail} with constant one in this range.

For $J>K$ put $Z_K=K^{-1}\sum_{k\le K}\sum_{n\ge M}Y_{k,n}$.
By orthogonality at distances greater than $l_n$ and
$\EE Y_{k,n}^2\le a_n$,
\[
 \|Z_K\|_2\le K^{-1/2}\sum_{n\ge M}\sqrt{(2l_n+1)a_n}.
\]
An average of $|Z_K|\circ F^j$ over $I$ is bounded by a constant
depending on $C$ times the two-sided ergodic maximal function
at $L$, because $|j|\le2CJ$. The $L^2$ maximal inequality and
Borel--Cantelli show that these averages vanish uniformly along
dyadic $K$. For intermediate $K$, dominate the nonnegative sum
by that up to the next dyadic integer and divide by $K$, losing
a factor at most two. The maximal bound at that integer still
applies since it only needs $|j|\le2CJ$. This proves \eqref{tail}.

\section{Uniform tightness}
Apply \cite[Sections~9--11]{PerEsc} on each row $F^jL$. Outside the events
bounded by \eqref{tail}, the remaining exceptions for bins $n\ge M$
are covered by the visit failure set $Z_M^{\rm bad}$ of~\cite{PerEsc} tested
at the corresponding oriented time $k$ from $F^jL$. Its frequency
tends to $\mu(Z_M^{\rm bad})$ by \eqref{source}, and this mass
tends to zero. This uses a common typical set for all integer shifts.

For clarity, let $p_{K,I}$ denote the empirical probability of
$B^k F^jL$. In each row, a primal minimum below $\eta e^{-M}$
outside the exceptions forces a small second minimum for a fraction
$>1-3d$ of a backward interval ending at $k$, with cutoff
$v_M=4\eta e^{-dM/2}$, $0<d<1/4$. The discrete maximal bound
in \cite[Section~11]{PerEsc} applies to that finite row. Add the inequalities
over $j$ before taking any limit. This gives
\[
 p_{K,I}(\lambda_1<\eta e^{-M},\lambda_2\ge v_M)
 \le \frac{3d}{1-3d}+\text{exceptional fraction}.
\]

Fix a positive second-minimum cutoff, take the upper limit in $K$
uniformly in $I$, then let $M\to\infty$ and $d\downarrow0$ through
a sequence. The last display gives vanishing joint tails. Two
independent dual vectors shorter than $u$ force
$\lambda_1<2u^2$ and $\lambda_2\ge 1/(3u)$ by the cross product
and integrality. Thus small dual second minima have vanishing
frequency. The dual test of~\cite{PerEsc} forces dual second minimum below
$4\eta e^{-M/16}$ for a fraction $>1/9$ of a backward interval
whenever the dual first minimum is below $\eta e^{-M}$ outside
the exceptions. Applying the same row estimate with factor nine
proves vanishing dual first-minimum tails. The primal and dual
tests may use different fixed $\eta$. By Mahler compactness,
every limit of $p_{K,I}$ gives full mass to $X$.

\section{Conditioning in a joint limit}
Record the pair
\[
 x=F^{k+j}L,\qquad z=B^k F^jL=A_kx,\qquad A_k=B^k F^{-k}.
\]
The first and third entries of $A_k$ coincide, so $A_k$ commutes
with $U$. In particular $w=U(-y(x))z$ is constant on each past
fiber as a function of $x$ for fixed $k$. For any weak limit
$\rho$ of these empirical pairs, the first marginal is $\mu$
by \eqref{source}, the second lives in $X$, and
\begin{equation}\label{resample}
  \law_\rho(x\mid \xi(x),w)=\mu_x^\xi
\end{equation}
where $\xi(x)$ denotes the past name and $\mu_x^\xi$ is the
original conditional law given that name.

Here are details. For continuous real $f$ on $K_0$, a bounded
past cylinder function $a$, and continuous $g$ on $\bar X$, consider
\[
 \big(f(x)-\EE_\mu(f\mid\xi)(x)\big)\,a(x)\,g(w).
\]
Its empirical mean tends to zero. First replace $f$ by
$f_r=\EE_\mu(f\mid\xi_r)$, for an integer $r\ge1$. The last two
factors are past-measurable in $x$ since the source law is standard
Borel and they are constant on the conditional fibers.

At $j=0$ the product with the centered $f_r$ is measurable at
$k+r$ with zero conditional expectation at $k$. Null sets are
harmless by invariance and countability. The residue-class argument
of Section~4 with fixed length $r$ gives uniform convergence for
$J\le K$. For $J>K$ the centered $K$-average at $j=0$ has
$L^2$ norm $O_r(K^{-1/2})$. Apply the same two-sided maximal
inequality, now along $K=l^2$, $l=1,2,\ldots$. The adjacent
ratios tend to one, so boundedness permits signed interpolation
uniformly in $I$ using $|j|\le 2CJ$. Finally \eqref{source} applied
to $|f-f_r|$ removes the replacement since $\xi_r$ increases to
the full field.

To pass to $\rho$, approximate the bounded $y$ uniformly by
finite-valued measurable functions. The action on $\bar X$ is
jointly continuous, hence $g(U(-y)z)$ is uniformly approximated on
this bounded range. The resulting products pass to the limit by
Section~3. Countable dense sets of continuous functions and past
cylinder indicators suffice, followed by a monotone class argument.
This proves \eqref{resample}, simultaneously for all the limits.

\section{A pair that excludes zero entropy}
The $\mu_x^\xi$ are nonatomic almost everywhere. Indeed the
conditional probability of the actual next $n$ symbols given the
past is the product of successive one-step probabilities. Its
negative logarithm divided by $n$ tends by Birkhoff to the
positive partition entropy. The probability of the singleton is
bounded by these probabilities. Integrating gives nonatomicity.

Under $\rho$ resample $x'$ independently given the past and $w$,
then put $z'=U(y(x'))w$. The pair $(x',z')$ has law $\rho$.
Conditional on the first sample, $z'\ne z$ almost surely. The
stabilizer of $z$ in $U$ is discrete, and $y$ is injective on the
past fiber. Thus only countably many coordinates give equality.
With a quotient metric from a right-invariant Riemannian metric
on $\SL_3(\R)$,
\[
  \dist(B^{-n}z,B^{-n}z')\le C_0 e^{-n\tau}
\]
by conjugating the bounded relative shear. No lower bound on
the target injectivity radius is needed.

Write $\nu$ for the target marginal. It is $B$-invariant by the
$k$ endpoints. Almost every $B$-ergodic component of $\nu$ has
positive entropy. To prove this, the two samples have the same
component label almost surely. For example take backward Birkhoff
averages of a countable determining family of compactly supported
Lipschitz functions. Their averages agree by exponential approach,
and they determine the component. Disintegrate the pair over this
label. Both marginals then equal the given component almost
everywhere, with distinct backward-asymptotic samples.

If one of these component laws has zero entropy, choose a countable
separating family of balls for which the backward itineraries of the
coupled pair eventually agree for each ball. Indeed for any center
the total length of the sets of separating radii at times $-n$ is
summable, by the distance bound. Fubini permits a dense countable
choice of radii at each of a dense countable set of centers.
For each such binary partition zero entropy says that the present
symbol is a measurable function of the strict past. This rule
holds simultaneously at all integer times for both marginals.
Agreement sufficiently far in the past propagates to time zero.
The balls separate points, contradicting $z\ne z'$.

\section{Identification on rectangles}
When $J\to\infty$ too, $\nu$ is invariant under the group
$\Gamma_0=\langle B,F\rangle$ by the two endpoint bounds.
Almost every $\Gamma_0$-ergodic component $\omega$ has positive
$B$-entropy. This follows by refining its decomposition into
$B$-ergodic components and using the entropy decomposition formula.
Average $\omega$ over a fundamental rectangle for $\Gamma_0$
in the full positive diagonal group $A$. The resulting probability
is $A$-invariant and ergodic, being a factor of the suspension of
the ergodic lattice action. Indeed an invariant function on the
suspension lifts to an essentially translation-invariant function
in the real group coordinate, hence a function of the other
coordinate invariant under $\Gamma_0$. The averaged law still has
positive $B$-entropy by the same decomposition formula, since
all translations commute with $B$.

By Einsiedler--Katok--Lindenstrauss \cite[Theorem~1.3 and Corollary~1.4]{EKL} this average equals $m$, since three is prime.
Haar is $B$-ergodic by Howe--Moore~\cite{HM}. As the translates in
the average are all $B$-invariant they must be Haar almost
everywhere by extremality. Hence $\omega=m$ and $\nu=m$.

There is also a joint conclusion for the grid in Section~6.
The joint limit is invariant under $(F,B)$ and $(F,F)$, hence
under $(\id,BF^{-1})$. The latter target transformation is
unbounded in its powers, so Haar is ergodic for it. Disintegrating
over the source gives $\rho=\mu\otimes m$, again by extremality.

\section{Continuous time and single-direction limits}
For rectangles replace the two integrals by translates of the
grid empirical measures over a cell of size $\Delta$ by $\tau$.
Boundary losses are $O(1/R+1/H)$. Haar is invariant under the
cell translations, proving continuous convergence. For any other
fixed mesh or mixed sampling, any limit is invariant under its
sampled steps or continuous directions by the endpoints.
Averaging it over the sampled cells gives the continuous limit.
Haar is ergodic under each nontrivial step, so extremality again
gives Haar. The argument works for every fixed mesh on the
original full-measure set, including phases varying modulo the mesh.

For a single moving translate choose $j=\lfloor t/\tau\rfloor$,
$K=\lfloor R/\Delta\rfloor$, $I=\{j\}$. Pass to a subsequence
where the phase $t-j\tau$ converges and the grid laws converge.
The continuous limit is the corresponding fixed phase translate
of the average over $0\le s<\Delta$ of $(D_s)_*\nu$. It is a
probability on $X$. Almost every $B$-ergodic component has positive
entropy by Section~7, also after averaging the translates by
uniqueness of ergodic decomposition. Grouping by flow components
and using entropy scaling gives the assertion at time one.
By Fubini almost every $v$ admits a good suspension phase.
Removing this phase only translates by a fixed $T$ element, so
the conclusions hold for $L(v)$.

Finally if uniformity in Theorem~\ref{rays} failed for a continuous
test on $\bar X$, choose offending $\nu_i\in\mathcal M_C(v)$ and
$H_i\to\infty$. Approximate each $\nu_i$ by a defining empirical
law with $R_i>i$, on the single continuous test obtained by
averaging the original test under $T_u$ for $0\le u\le H_i$,
with error below $1/i$. This contradicts Theorem~\ref{main}.
All the conclusions concern actual probabilities, so the resulting
weak convergence also holds on $X$.\hfill$\square$

\section{A consequence for individual translates}
For any open neighborhood $\mathcal O$ of $m$ in the probabilities
on $\bar X$, for almost every $v$,
\[
 \frac1H\left|\{t\in[b,b+H]:P_R(T_t L(v))\notin\mathcal O\}\right|
 \longrightarrow0
\]
in the same moving windows. Indeed every limit distribution of
these probabilities is supported on $D$-invariant laws by the
endpoint estimate. Its barycenter is $m$ by Theorem~\ref{main},
so it is the point mass at $m$. The identical argument applies
to a fixed discrete transverse mesh, in particular the period $h$
corresponding to powers of $\gamma^2$. A sparse sequence of bad
translates, even one containing zero, is still consistent with this
conclusion. This is the remaining issue for a single fixed ray.

\paragraph{Dependencies and verification.}
This companion manuscript uses the conditional partition and finite-horizon tightness estimates from~\cite{PerEsc} together with measure classification from~\cite{EKL} and ergodicity from~\cite{HM}. The accompanying script \texttt{check\_rectangles.py} independently verifies moving-interval orientations, shear recentering identities, and martingale residue scheduling.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}